\documentclass[11pt,a4paper]{article}
\usepackage[left=30mm,right=30mm,top=25mm,bottom=26mm,headheight=14pt,headsep=13pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\definecolor{link}{HTML}{155459}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={The largest classes of binary words with a common prefix normal form},pdfauthor={Xiaobing Ma, Kezhuo Yang, and Daoyan Chen}}
\title{The largest classes of binary words with a common prefix normal form}
\author{Xiaobing Ma \and Kezhuo Yang \and Daoyan Chen}
\date{}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}
 {-3.1ex plus -.7ex minus -.4ex}{1.25ex plus .3ex}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}
 {-2.6ex plus -.6ex minus -.3ex}{.85ex plus .3ex}{\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}
 {-1.9ex plus -.4ex minus -.2ex}{-.64em}{\normalsize\bfseries}}
\makeatother
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\lgx}{\log_2}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\thispagestyle{plain}
\begingroup\centering
{\fontsize{19}{22}\selectfont\bfseries The largest classes of binary words\\[2pt]
with a common prefix normal form\par}
\vspace{12pt}
{\large Xiaobing Ma\textsuperscript{1}\qquad Kezhuo Yang\textsuperscript{2}\qquad Daoyan Chen\textsuperscript{3}\par}
\vspace{7pt}
{\footnotesize
\textsuperscript{1}South China University of Technology\qquad
\textsuperscript{2}Shanghai Jiao Tong University\\[2pt]
\textsuperscript{3}Harbin Institute of Technology, Shenzhen\par}
\endgroup
\vspace{10pt}
\begingroup\small
\noindent\textsc{Abstract.}\enspace For each length $k$, record the maximum number of ones in a length-$k$ factor of a binary word. How many words of length $n$ can have the same record? We prove that the largest such class has size $2^{n-\Theta(\sqrt n)}$. The upper bound requires only the maxima for $k\ge\lceil n/2\rceil$. The lower bound still holds if we also prescribe the minima and the leftmost occurrences of both extrema at every length. In particular, the same estimate holds for the largest class with a common set of factor Parikh vectors. For the upper bound we count contacts of two walks with moving barriers. For the lower bound we prescribe visits to the two edges of a strip at times chosen from complementary base-four digits.\par
\endgroup

\section{Introduction}

Consider the two words of length $23$ that differ only in the underlined letters.
\[
  \mathtt{000100111100}\,\underline{\mathtt{01}}\,\mathtt{110000100}
  \qquad\text{and}\qquad
  \mathtt{000100111100}\,\underline{\mathtt{10}}\,\mathtt{110000100}
\]
For every factor length, both words have the same maximum and minimum numbers of ones, and the same leftmost positions attaining them. At length $10$, the maximum is seven and the minimum is three, first attained after six and ten letters, respectively. How large can a class of indistinguishable words be?

For $x=x_1\cdots x_n\in\{0,1\}^n$, write $C_x(i,k)=\sum_{j=i+1}^{i+k}x_j$ for the number of ones in the factor of length $k$ starting after $i$ letters. Put $F_x(0)=0$ and, for $1\le k\le n$, set
\[
 F_x(k)=\max_{0\le i\le n-k} C_x(i,k),\qquad
 f_x(k)=\min_{0\le i\le n-k} C_x(i,k).
\]
Let $p_x(k)$ and $q_x(k)$ be the least indices $i$ attaining the maximum and minimum, respectively. Denote by $M_n$, $P_n$ and $L_n$ the largest sizes of classes defined by equality of $F$, of $(F,f)$ and of $(F,f,p,q)$, respectively. Each maximum is taken separately.

\begin{theorem}\label{main}
There are absolute constants $0<c<C$ such that, for all sufficiently large $n$,
\[
  2^{n-C\sqrt n}\ \le\ L_n\ \le\ P_n\ \le\ M_n\ \le\ 2^{n-c\sqrt n}.
\]
The upper bound needs only the maxima for lengths $k\ge\ceil{n/2}$.
\end{theorem}

Thus $n-\lgx S_n=\Theta(\sqrt n)$ for each of the three class sizes $S_n$. Equivalently, a decoder given any one of these records needs $n-\Theta(\sqrt n)$ additional bits in the worst case. Indeed, a fixed-length message must distinguish the members of a largest class, and indexing within each class attains $\ceil{\lgx S_n}$ bits. This interpretation places no bound on decoding time.

\paragraph{Relation to prefix normal forms.}
The differences $F_x(k)-F_x(k-1)$ form the $1$-prefix normal form of $x$ \cite{FL}. These differences are binary, and subadditivity of $F_x$ makes each prefix of the resulting word a maximizer for its length. Since $F_x(0)=0$, the form also determines $F_x$. The sequence $M_n$ is \href{https://oeis.org/A238110}{OEIS A238110}.

The Parikh set of a binary word records the pairs of counts of zeros and ones in its factors, without multiplicities. Sliding a window by one letter changes its count by at most one. Thus for each length $k$ the attainable numbers of ones form the whole integer interval from $f_x(k)$ to $F_x(k)$ \cite[Lemma~3 and Theorem~4]{BF}. It follows that $P_n$ is the largest size of a class with a common Parikh set. These two class-size questions appear as Problems~2 and~6 in Lipt\'ak's list \cite{L}.

\paragraph{Previous bounds.}
Balister and Gerke \cite[Theorem~2]{BG} constructed a class of size $2^{n-O(\sqrt{n\log n})}$ for the maximum record by concatenating Catalan blocks of equal length. Their first theorem concerns the number of distinct forms. For a common Parikh set, the abstract of He \cite{He} reports
\[
 2^{n-O(\sqrt{n\log(n+1)})}\le P_n\le O(2^n/n).
\]
Theorem~\ref{main} removes the factor $\sqrt{\log n}$ from the loss in the exponent of the construction, even with both leftmost positions prescribed. The opposite bound gives the same order of loss from the long-window maxima alone. Section~\ref{sec:lean} gives explicit finite inequalities.

\paragraph{Proof strategy.}
A factor of length $n-r$ omits $i$ letters on the left and $j$ on the right, with $i+j=r$. We show that every such $r$ must be a sum of two contact times, one from each end. Covering a linear number of values of $r$ forces at least one walk to make $\Omega(\sqrt n)$ contacts. A weighted walk estimate bounds the probability of so many contacts.

The construction uses the same counting principle in reverse. Complementary digits provide many differences from a small set of times. We prescribe visits to both boundaries of a strip at those times. The key is to control how often the walk has to cross the strip while ensuring that each required length occurs in both directions. All logarithms are to base two.

\section{An upper bound without locations}
\begin{lemma}\label{contact}
Let $A=(A_i)_{i=0}^m$ start at zero with independent fair $\{0,1\}$ increments, and let a deterministic integer sequence $h$ start at zero with increments in $\{0,1\}$. Write $\mathcal S=\{A_i\ge h_i,\ 0\le i\le m\}$ and $Z=\#\{0\le i\le m:A_i=h_i\}$. For $\rho=8/7$ and each integer $t\ge0$,
\[
 \Prb(\mathcal S,\ Z\ge t)\le\sqrt{m+1}\,\rho^{1-t}.
\]
\end{lemma}
\begin{proof}
On $\ell^2(\{0,1,\ldots\})$ let $S$ be the right shift, with $(Sv)_0=0$. The column vector of masses of the gaps $A_i-h_i$, killed on becoming negative, evolves by $T_0=(I+S)/2$ or $T_1=(I+S^*)/2$, according to the next increment of $h$. By the parallelogram identity,
\begin{align*}
 \|T_0v\|^2 &=\|v\|^2-\tfrac14\|v-Sv\|^2 \le\|v\|^2-\tfrac14|v_0|^2,\\
 \|T_1v\|^2 &=\|v\|^2-\tfrac12|v_0|^2-\tfrac14\|v-S^*v\|^2
 \le\|v\|^2-\tfrac14|v_0|^2 .
\end{align*}
Let $W$ multiply coordinate zero by $\rho$ and leave all other coordinates unchanged. Applying these estimates to $Wv$ shows that $T_b W$ is a contraction for either $b$, since $3\rho^2/4\le1$. Start with $v=e_0$ and apply these weighted transitions for $m$ steps. The resulting vector $v_m$ has norm at most one and support in $[0,m]$. The first $m$ weights account for contacts at times $0,\dots,m-1$. Counting the final contact gives $\E[\one_{\mathcal S}\rho^Z]=\|Wv_m\|_1\le \rho\sqrt{m+1}$. Markov's inequality gives the claim.
\end{proof}

\paragraph{The two ends of the word.}
Fix $1\le m\le\floor{n/2}$ and a feasible table $F(n-m),\ldots,F(n)$. Sample a uniform word, and let $\mathcal E$ be the event of matching this table. Let $A_i$ and $B_i$ count ones in the first and last $i$ letters, for $0\le i\le m$. Before conditioning, $A$ and $B$ are independent. On $\mathcal E$, taking complements of windows gives
\[
 g(r):=F(n)-F(n-r)=\min_{i+j=r}(A_i+B_j),\qquad 0\le r\le m.
\]
The left side is fixed before sampling. Given $B$, define the barrier
\[
 h_i(B)=\max_{0\le r\le m}\{g(r)-B_{(r-i)_+}\}
       =\max_{i\le r\le m}\{g(r)-B_{r-i}\}.
\]
Here $x_+=\max(x,0)$. The second equality uses monotonicity of $g$. In the first maximum every term has increments in $\{0,1\}$ as $i$ increases, so the maximum does too. On $\mathcal E$, $A_i\ge h_i(B)$ and $B_j\ge h_j(A)$. Put
\[
 I=\{i:A_i=h_i(B)\},\qquad J=\{j:B_j=h_j(A)\}.
\]
If $i+j=r$ and $A_i+B_j=g(r)$, the term indexed by $r$ forces equality in both inequalities. Consequently $\{0,\dots,m\}\subseteq I+J$. Since $|I+J|\le |I||J|$, at least one of $I,J$ has cardinality at least $\ceil{\sqrt{m+1}}$.

Condition only on $B$. If $h_0(B)>0$, matching is impossible. Otherwise $h_0(B)=0$ by the term $r=0$, and Lemma~\ref{contact} bounds the probability of matching with $|I|\ge\ceil{\sqrt{m+1}}$. Exchanging the ends and taking a union bound gives
\begin{equation}\label{upper}
 \Prb(\mathcal E)\le 2\sqrt{m+1}\,\rho^{1-\ceil{\sqrt{m+1}}}.
\end{equation}
Take $m=\floor{n/2}$ and $t=\floor{\sqrt m}$. The formal proof uses the weaker bound $2(m+1)(7/8)^t$, obtained by counting paths with integer weights. It also follows from \eqref{upper} since $\ceil{\sqrt{m+1}}=t+1$. For $t\ge4096$ and $a=\floor{t/16}$, we have $2(m+1)\le512(a+1)^2\le2^a$, the last inequality by induction starting at 256. Also $2^{2a}\le(8/7)^t$ since $(8/7)^8>2$. Thus the probability is at most $2^{-a}$. Multiplying by $2^n$ gives the upper bound of Theorem~\ref{main} even for the restricted record.

\paragraph{A consequence for min-plus convolution.}
For two walks of length $m$ starting at zero with increments in $\{0,1\}$, record the values of $\min_{i+j=r}(A_i+B_j)$ for $0\le r\le m$. The largest possible number of ordered pairs is $2^{2m-\Theta(\sqrt m)}$. For the upper bound, the proof of \eqref{upper} uses only the prescribed minima. A feasible list of minima starts at zero and has increments in $\{0,1\}$, by extending or shortening a pair of prefixes by one step. Conversely, split a common-$F$ class of size $M_{2m}$ into halves and read the second half backwards. Each word yields a distinct pair with the same prescribed values.

\section{Many walks with fixed visits near the boundary}

Represent the word by $S_i=2\sum_{j=1}^i x_j-i$. Then $2C_x(i,k)-k=S_{i+k}-S_i$. Keep the walk in $[0,H]$, with $H\ge16$ even. Our goal is to prescribe visits to 0 and $H$ while retaining many choices between visits. In fact, we fix \emph{all} visits to $0,1,H-1,H$, including their heights. The two inner levels will be needed for odd factor lengths.

\begin{lemma}\label{mass}
Let $D,b,q$ be nonnegative integers with $D\ge8$. Consider walks of length $b$ from 1 with steps $\pm1$ staying strictly between 0 and $D$. If $b+2\le2^q$, some endpoint is reached by at least
\[
  2^{b-2q-32(\floor{b/D^2}+1)}
\]
such walks.
\end{lemma}

\begin{proof}
Let $w_b(i)$ count walks ending at $i$, with zero counts at the barriers. Put $u_i=i(D-i)$, $v_i=u_i(D^2+u_i)$. This polynomial vanishes at both ends, and for $0<i<D$,
\[
 v_{i-1}+v_{i+1}=2v_i-12u_i+2\ge 2(1-6/D^2)v_i .
\]
The inequality uses $v_i\ge D^2u_i$. Multiplying the two-neighbour recurrence by $v_i$ and summing over $1\le i<D$ gives
\[
 \sum_i w_b(i)v_i\ge 2^b (1-6/D^2)^b v_1 .
\]
There are at most $b+1$ reachable heights. Each satisfies $i\le b+1$ and $v_i\le2i v_1$, since $u_i\le i u_1$ and $u_i\le D^2$. The sum is therefore at most $2^{2q+1}v_1\max_i w_b(i)$. In any block of at most $\floor{D^2/12}$ steps the factor $(1-6/D^2)$ raised to the block length is at least $1/2$ by Bernoulli's inequality. Since $\floor{D^2/12}\ge D^2/24$, at most $24(\floor{b/D^2}+1)$ blocks suffice. Absorbing the extra factor of two from the endpoint estimate proves the lemma.
\end{proof}

\paragraph{Filling a gap.}
Between two prescribed visits to heights in $\{0,H\}$ separated by $2m$ steps, choose $q\ge0$ with $m\le2^q$. Let $\delta$ be one if the heights differ and zero otherwise. When $\delta=1$, require $2m\ge H$. We claim that the logarithm of the number of fillings with common boundary visits is at least
\begin{equation}\label{charge}
  2m-256\big(q+1+H\delta+\floor{m/H^2}\big).
\end{equation}
For a return to 0 and $m\ge2$, start with two up-steps and end with two down-steps. Take two independent choices in Lemma~\ref{mass} with $D=H-2$, $b=m-2$ and the same endpoint. Lift each by one unit and concatenate the first with the time reversal of the second. The two choices can be recovered by cutting at the midpoint. Between the two initial up-steps and the two final down-steps, all heights lie in $[2,H-2]$. Squaring the count proves \eqref{charge}, since $\floor{b/D^2}<2(\floor{m/H^2}+1)$. For $m=0,1$ use the empty walk or one up-step followed by a down-step. Reflection gives returns to $H$.

For different endpoint heights first cross monotonically in $H$ steps, then use a return of length $2m-H$ at the new height. The term $H\delta$ covers this cost. The choices in separate gaps multiply, as all gap lengths and endpoints are prescribed.

\section{A construction at several scales}
Fix $n\ge2^{30}$. Choose the largest integer $k$ with $32\cdot16^k\le n$, and put
\[
 H=2^k,\qquad R=4^k=H^2,\qquad J=2k,\qquad N=4^J=R^2 .
\]
Then $k\ge4$, $32N\le n<512N$ and $N\ge256R$. Until we return to factor lengths, a time $t$ denotes the even walk time $2t$. Call a visit low or high according as its height is $0$ or $H$. For a gap of $m$ time units take the least integer $q\ge0$ for which $m\le2^q$. Its cost is $q+1+H\delta$ as in \eqref{charge}. We sum these costs over consecutive gaps, accounting separately for the terms $\floor{m/H^2}$.

\subsection{Building blocks}
For $j\ge0$ put
\[
 A_j=\Big\{\sum_{i=0}^{j-1}a_i4^i:a_i\in\{0,1\}\Big\},
 \qquad s_j=(4^j-1)/3 .
\]
Complementing the digits gives $s_j-A_j=A_j$. Splitting each base-four digit into a sum from $\{0,1\}+\{0,2\}$ gives $A_j+2A_j=\{0,\ldots,4^j-1\}$. These are the finite digit sets of Raikov and St\"ohr \cite[Section~3]{Nat}.

For $j\ge k+1$ and $e\in\{1,2\}$ prescribe the following visits in a block starting at $x$ and ending at $x+e s_j+2eR$.
\[
 \begin{array}{ll}
 S_{2t}=0 & (t\in x+e A_j),\\
 S_{2t}=H & (t\in x+2eR+e A_j).
 \end{array}
\]

\paragraph{Cost of one level.}
The pattern $x+e A_j$ at just one height has cost at most $8\cdot2^j-(2j+4)$. A singleton has no gaps. To pass from $j$ to $j+1$, use two copies translated by $e4^j$ relative to each other. The joining gap is at most $2\cdot4^j$ and contributes at most $2j+2$. This gives the asserted bound by induction.

\paragraph{Cost of both levels.}
For $j\ge k+1$ the displayed block has cost at most $40\cdot2^j-(2j+4+H)$. At $j=k+1$ the two single-level patterns are separated by $e(2R-s_{k+1})\ge2R/3$, long enough for a crossing. The joining gap is at most $4R$, so the bound follows from the single-level estimate with an added $2k+3+H$. For the induction step take two copies of the entire block separated in starting time by $e4^j$. The gap between them is
\[
 e(4^j-s_j-2R)\ge 2R/3,
\]
because $4^j\ge4R$. The cost of this gap is at most $2j+2+H$, and the two copies prescribe precisely the level $j+1$ visits. The total is at most
\[
 2\big[40\cdot2^j-(2j+4+H)\big]+2j+2+H
  =40\cdot2^{j+1}-(2j+6+H).
\]
Since $2^J=R$, the cost at level $J$ is at most $40R$.

\subsection{Placing the blocks}
Set $T=\floor{n/2}$, $x=100R$, $s=s_J$, $y=x+s+10R$, and $D=T-(y+2s+4R)$. Place the initial block $(x,e=1)$ at level $J$ and place a row of blocks with $e=2$ from starting time $y$ to starting time $y+D$, inclusive. The last visit is at $T$. Since $3s=N-1$, we have $D=T-N-114R+1$, so $14N\le D\le256N$.

Make $\ell=\floor{D/(3N/4)}$ gaps between successive starting times, initially all equal to $3N/4$. Here $18\le\ell\le341$. The remainder is less than $3N/4$, so we can distribute it in integer units with at most $N/8$ added to each gap. This gives the last starting time exactly, with every spacing in $[3N/4,7N/8]$.

From the end of the initial block to the start of the row the gap is $8R$. Between row blocks it is at least $3N/4-2s-4R\ge H$ since $N\ge256R$. Each connecting gap is at most $N$ and costs at most $2J+1+H\le10R$.

\subsection{Covering both directions}

Take a row block starting at $z$. Let $d$ be the time of a visit in that block minus the time of a visit in the initial block. The digit identities give $2A_J-A_J=\{-s,\ldots,2s\}$. For a low visit followed by a high one, $d$ ranges over $z-x+4R+(2A_J-A_J)$. For the reverse change of height, it ranges over $z-x-2R+(2A_J-A_J)$. Writing $u=d-(z-x)+s+2R$ gives the two integer ranges in Figure~\ref{fig:cover}(a). Each contains $N$ integers. Their intersection is $[6R,N)\cap\mathbb Z$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
 x=1pt,y=1pt,font=\small,inner sep=0pt,outer sep=0pt,
 edgeguide/.style={black!45,dash pattern=on 1.3pt off 1.8pt,line width=.42pt},
 measure/.style={draw=black!78,line width=.53pt},
 span/.style={decorate,decoration={brace,mirror,amplitude=3.6pt},line width=.6pt,draw=link},
 interval/.style={draw=black!90,line width=1.05pt},
 shared/.style={draw=link,line width=1.7pt}]
 % The same horizontal length (94 pt) represents N-6R in both panels.
 \begin{scope}[shift={(38,0)}]
  \node at (65,101) {\textbf{(a)}\enspace Values of $u$ for one block};
  \fill[link!13] (30,26) rectangle (124,69);
  \foreach \x/\lab in {0/0,30/6R,124/N,154/N+6R}{
    \node at (\x,80) {$\lab$};
  }
  \draw[edgeguide] (0,72)--(0,60);
  \draw[edgeguide] (154,72)--(154,36);
  \foreach \x in {30,124} \draw[edgeguide] (\x,72)--(\x,24);
  \node[anchor=east] at (-10,60) {$H\to0$};
  \node[anchor=east] at (-10,36) {$0\to H$};
  \draw[interval] (0,60)--(124,60);
  \draw[interval] (30,36)--(154,36);
  \foreach \y in {60,36} \draw[shared] (30,\y)--(124,\y);
  \fill (0,60) circle (2.15pt);
  \fill[link] (30,36) circle (2.15pt);
  \draw[fill=white,draw=link,line width=1pt] (124,60) circle (2.1pt);
  \draw[fill=white,line width=.95pt] (154,36) circle (2.1pt);
  \draw[span] (30,22)--(124,22);
  \node[text=link] at (77,7) {$N-6R$};
 \end{scope}
 \begin{scope}[shift={(245,0)}]
  \node at (74,101) {\textbf{(b)}\enspace Values of $d$ for adjacent blocks};
  \fill[link!13] (71,26) rectangle (94,69);
  \draw[edgeguide] (0,74)--(0,60);
  \draw[edgeguide] (71,74)--(71,24);
  \draw[edgeguide] (94,69)--(94,24);
  \node[anchor=east] at (-10,60) {$I_z$};
  \node[anchor=east] at (-10,36) {$I_{z'}$};
  \draw[measure,<->,>=stealth] (0,74)--(71,74);
  \node at (35.5,83) {$z'-z\le 7N/8$};
  \draw[interval] (0,60)--(94,60);
  \draw[interval] (71,36)--(165,36);
  \foreach \y in {60,36} \draw[shared] (71,\y)--(94,\y);
  \fill (0,60) circle (2.15pt);
  \fill[link] (71,36) circle (2.15pt);
  \draw[fill=white,draw=link,line width=1pt] (94,60) circle (2.1pt);
  \draw[fill=white,line width=.95pt] (165,36) circle (2.1pt);
  \draw[span] (71,22)--(94,22);
  \node[text=link] at (82.5,7) {$\ge N/8-6R$};
 \end{scope}
\end{tikzpicture}
\caption{\small Shading marks the common integers. The braces give their number in (a) and a lower bound in (b). One time unit equals two steps. The intervals are not to scale.}
\label{fig:cover}
\end{figure}

Returning to $d$, both directions occur for every integer in
\begin{equation}\label{both}
 I_z=\{z-x+4R-s,\ldots,z-x-2R+2s\}.
\end{equation}
For consecutive starts $z<z'$, the shift $z'-z$ is at most $7N/8$. Thus $I_z$ and $I_{z'}$ share at least $N-6R-7N/8=N/8-6R>0$ integers (Figure~\ref{fig:cover}(b)). The intervals therefore cover every integer from $14R$ at $z=y$ through $T-106R$ at $z=y+D=T-2s-4R$.

\paragraph{The initial segment.}
Prescribe a low visit at every integer time from $0$ to $20R$. Rise to $H$ in $H/2$ time units, prescribe high visits at every integer time for a further $20R$ units, and descend to $0$ in $H/2$ units. Join the last visit to the initial block by a return of length $60R-H$ in these units. The total cost is at most
\[
 40R+2(k+H)+(2k+7)\le200R .
\]
For $H/2\le d\le14R$, take the visits at $20R+H/2$ and $40R+H$ as right endpoints. Moving back $d$ units from each gives a visit on the opposite level. Together with \eqref{both}, this covers all integers from $H/2$ to $T-106R$ in both directions. The initial segment, the first block and at most $401$ row blocks with their incoming gaps cost at most
\[
 200R+40R+401(10R+40R)\le30000R .
\]

\subsection{Fixing the first occurrences}

Return to individual walk steps. Fill every gap using \eqref{charge}. If $n$ is odd, append one down-step from $H$. All resulting walks have the same final height and the same visits to each of $0,1,H-1,H$. Put $r=220R$ and keep a largest subfamily with the same first and last $r$ bits. There are at most $2^{2r}$ choices for the two ends. We check that the four records agree for each factor length $h$.

\paragraph{Short factors.}
If $h\le H$, the two monotone crossings in the initial segment realize changes $+h$ and $-h$ within the first $2(40R+H)\le r$ steps. Any earlier occurrence is also in the fixed prefix.

\paragraph{Intermediate factors.}
Suppose $h>H$ and $2\ceil{h/2}+r\le n$. Then $d=\ceil{h/2}$ satisfies $H/2\le d\le T-110R$. The prescribed pairs give both changes $\pm H$ at length $2d$. Moving each right endpoint back one step gives both changes $\pm(H-1)$ at length $2d-1$. These changes are extremal by confinement and parity. For even $h$ an increase of $H$ requires the endpoint heights $(0,H)$. For odd $h$ an increase of $H-1$ requires $(0,H-1)$ or $(1,H)$. The decreases use the reversed pairs. Since every visit to these four heights is fixed, the complete sets of maximizing and minimizing starts agree, including the least starts.

\paragraph{Long factors.}
In the remaining case $n-h\le r$. The complement of each factor is contained in the fixed ends, and the final height fixes the total number of ones. Hence every count at every start agrees.

\paragraph{Counting the family.}
The sum of the terms $\floor{m/H^2}$ is at most $\floor{n/H^2}$. Allowing for the odd final step and the fixed end segments, the total loss in the logarithm is bounded by
\[
 512\big(30000R+\floor{n/H^2}+1\big)+440R\le4\,000\,000\,t ,
 \qquad t=\floor{\sqrt{\floor{n/2}}}.
\]
Indeed $n/H^2<512R$ and $t\ge4R$. This proves the lower bound in Theorem~\ref{main}.\hfill$\square$

\section{Caterpillar trees with a common leaf function}

A caterpillar is a tree whose nonleaf vertices form a path, possibly a single vertex. For a tree $T$ on $m$ vertices let $\ell_T(j)$ be the maximum number of leaves in an induced subtree on $j$ vertices, $3\le j\le m$. Smaller orders give no information about $T$. Write $G_m$ for the largest possible number of pairwise nonisomorphic caterpillars with the same function $\ell_T$.

\begin{corollary}
For $n\ge0$,
\[
 \frac{M_n}{2}\le G_{n+3}
 \le\frac{M_n+2^{\ceil{n/2}}}{2}.
\]
In particular $G_{n+3}\sim M_n/2$, and $n-\lgx G_{n+3}=\Theta(\sqrt n)$.
\end{corollary}

\begin{proof}
We use the word--caterpillar correspondence of Blondin Mass\'e et al.\ \cite{Cat} (Definition~4.5 and Theorem~6.1 in the preprint). We include the argument to specify the size shift and the treatment of mirror images.

Write $x=1^{r_1}0\,1^{r_2}0\cdots 0\,1^{r_d}$, allowing $r_i=0$. Build a path on $d$ vertices and attach leaves so that its $i$th vertex has degree $r_i+2$. For $d=1$ attach $r_1+2$ leaves. This gives $n+3$ vertices. The inverse reads the degrees of the nonleaf path in order and subtracts two. Hence isomorphism classes correspond exactly to reversal orbits.

For $0\le k\le n$ we have
\[
                       \ell_T(k+3)=F_x(k)+2.
\]
Indeed, $q$ consecutive path vertices can support $2+\sum r_i$ leaves outside the segment, with the sum over those vertices. This counts adjacent path vertices outside the segment as potential leaves. A factor with $f$ ones and $k-f$ zeros determines a segment of $q=k-f+1$ vertices with $\sum r_i\ge f$. Choose $f+2$ leaves, keeping at least one at each end if $q>1$. The induced subtree has $k+3$ vertices. When $k=0$, use any one path vertex and two neighbors.

Conversely, an induced subtree on $k+3$ vertices with $l$ leaves has $q=k+3-l$ nonleaf vertices forming a segment of the original path. It has $l\le2+\sum r_i$. The corresponding runs with their intervening zeros have total length at least $(l-2)+(q-1)=k$. Any length-$k$ factor in them has at most $q-1$ zeros and therefore at least $l-2$ ones. This proves the identity.

Each $F$-class $C$ is closed under reversal. If $p_C$ of its elements are palindromes, the number of orbits in $C$ is $(|C|+p_C)/2$. Use a class of size $M_n$ for the lower bound, and $p_C\le 2^{\ceil{n/2}}$ for the upper bound. Theorem~\ref{main} gives $2^{\ceil{n/2}}/M_n\to0$.
\end{proof}

\newpage
\section{Formal verification and open questions}\label{sec:lean}

The Lean~4.12.0 proof of the integer form of Theorem~\ref{main} uses only the standard library. For each $n\ge 2^{30}$, \texttt{WindowPaper.theorem\_one} proves attainment and maximality for all three records and gives nonnegative integers $a,b$ satisfying
\begin{align*}
 n&\le2048a^2, & b^2&\le8\cdot10^{12}n,\\
 2^n&\le L_n\,2^b, & M_n\,2^a&\le2^n,
\end{align*}
together with $L_n\le P_n\le M_n$. The same $a$ works in $|\mathcal C|\,2^a\le2^n$ for every family $\mathcal C$ agreeing on all maxima of lengths at least $\ceil{n/2}$. Taking logarithms gives, for $S_n\in\{M_n,P_n,L_n\}$,
\[
  \sqrt{n/2048}\ \le\ a\ \le\ n-\lgx S_n\ \le\ b\ \le\ \sqrt{8\cdot10^{12}n}.
\]
In fact, the proof takes $a=\floor{t/16}$ and $b=4\,000\,000\,t$ for $t=\floor{\sqrt{\floor{n/2}}}$. These constants are not optimized.

In \texttt{PaperCheck.lean}, each factor is a list slice obtained by dropping $i$ bits and taking $k$. Strict inequalities at earlier starts specify the leftmost occurrences. The file \texttt{TheoremOne.lean} also establishes the Parikh set equivalence. The applications to coding, convolution and caterpillars are deductions in this paper.

\paragraph{Open questions.}
Theorem~\ref{main} gives the order of the logarithmic deficit for the largest classes in Problems~2 and~6 of \cite{L}. Does $(n-\lgx M_n)/\sqrt n$ converge? The same question remains for $P_n$ and $L_n$. A simple closed formula for the largest class sizes and the distribution of the other class sizes remain open.

\paragraph{Use of computational tools.}
OpenAI Codex contributed to problem selection, literature searches, proof development, Lean formalization, internal checks and writing. The formal proofs were rebuilt from source and the safe declarations replayed with the same Lean kernel over a fresh standard-library environment. The Lean statement depends only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\medskip
\noindent{\footnotesize
\textsc{Xiaobing Ma}\enspace\href{https://orcid.org/0009-0009-4551-1916}{ORCID 0009-0009-4551-1916}\par
\noindent\textsc{Kezhuo Yang}\enspace\href{https://orcid.org/0009-0008-8261-0596}{ORCID 0009-0008-8261-0596}\par
\noindent\textsc{Daoyan Chen}\enspace\href{mailto:2024312149@stu.hit.edu.cn}{\texttt{2024312149@stu.hit.edu.cn}}\par}
\end{document}